\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,
            bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\def\Z{\mathbb{Z}}
\newcommand{\CE}{\operatorname{CE}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\Occ}{\mathcal O}
\newcommand{\Tree}{\mathcal T}
\newcommand{\Path}{\mathcal P}
\newcommand{\Merge}{\mathcal M}
\newcommand{\Fib}{\mathbf f}
\newcommand{\TM}{\mathbf t}
\newcommand{\Ex}{\mathbf z}
\newcommand{\word}[1]{\mathtt{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\begin{document}

\author{Jeffrey Shallit\\
School of Computer Science\\
University of Waterloo\\
Waterloo, ON  N2L 3G1 \\
Canada\\
\href{mailto:shallit@uwaterloo.ca}{\tt shallit@uwaterloo.ca}}

\title{Critical exponents and the number of unbordered factors}
\maketitle

\begin{abstract}
A word is said to be {\it bordered\/} if it (nontrivially)
begins and ends with the same word, such as the English word
{\tt ionization}; otherwise, it is {\it unbordered}.  It is well known
that the unbordered factors of the
infinite Fibonacci word $\bf f$ are very sparsely distributed.
More precisely, it has $\Theta(\log N)$ unbordered
factors of length $\leq N$.  

A word $x$ has period $p$ if $x[i]=x[i+p]$ for all indices $i$ that
make sense; the minimum positive period of $x$ is written $\per(x)$.
The {\it exponent\/} of $x$ is $ \exp(x) = |x|/\per(x)$.  The {\it critical
exponent} $\CE({\bf x})$ of an infinite word is the supremum,
over all nonempty finite factors $y$ of $\bf x$, of $\exp(y)$.
It is well known that $\bf f$ has critical exponent
$2+ \varphi$, where $\varphi = (1+\sqrt{5})/2$.  

We show that for all infinite words
with critical exponent $e$ below the threshold $2+\varphi$, the
number of unbordered factors of length $\leq N$ is at least
$N^\epsilon$, for some $\epsilon > 0$ that depends on $e$.
\end{abstract}

\section{Introduction}
A \emph{factor} is a contiguous block of letters. A \emph{border} of a
finite word \(v\) is a nonempty proper prefix of \(v\) that is also a
suffix of \(v\). A word with no border is \emph{unbordered}.

How many lengths occur among the unbordered factors of an infinite
word? For the Fibonacci word, only the Fibonacci lengths occur. For
the Thue--Morse word, at least five of every six consecutive lengths
occur. We show that a restriction on repetitions rules out the slow
growth of the Fibonacci example over \emph{every finite alphabet}.
The same is true for the cumulative number of factors, up to length $N$.

\subsection{Two counts and one measure of repetition}
For an infinite word \(X\), let \(u_X(r)\) count the distinct unbordered
factors of length \(r\). Define
\[
 U_X(N)=\sum_{r=1}^N u_X(r),\qquad
 D_X(N)=\bigl|\{r:1\le r\le N,\ u_X(r)>0\}\bigr|.
\]
Thus \(U_X\) counts words and \(D_X\) counts lengths. Several different
words may contribute to a single length, so \(D_X(N)\le U_X(N)\).

Write \(|v|\) for the length of \(v\). A positive integer \(p\le |v|\) is a \emph{period} of \(v\) if letters
\(p\) positions apart agree wherever both positions lie in \(v\).
For nonempty \(v\), write \(\per(v)\) for the least period and
\(|v|/\per(v)\) for the \emph{exponent}. The \emph{critical exponent}
\(\CE(X)\) is the supremum of the exponents of the nonempty factors
of \(X\). For a nonempty word \(v\), the power \(v^k\) consists of \(k\)
consecutive copies of \(v\). We call \(v^2\) a \emph{square}. Put
\[
             \varphi=\frac{1+\sqrt5}{2},\qquad \gamma=2+\varphi .
\]

\subsection{The Fibonacci word}
A \emph{substitution} replaces every letter simultaneously by a
prescribed word. Starting with \(0\), the substitution \(0\mapsto01,\ 1\mapsto0\)
gives the nested prefixes \(0,01,010,01001,\ldots\) of the Fibonacci
word \(\Fib=0100101001001\cdots\). Mignosi and Pirillo
\cite[Proposition~6]{MP} proved that \(\CE(\Fib)=\gamma\).

Exactly two unbordered factors of \(\Fib\) occur at each Fibonacci
length \(1,2,3,5,8,13,\ldots\), and none at any other length.
Chuan~\cite{Chuan} and later Currie and Saari~\cite[Lemma~7]{CS}
characterized the unbordered factors of families containing \(\Fib\).
For the Fibonacci case see Harju and K\"arki~\cite[Lemmas~2--3]{HK}
and Mousavi, Schaeffer, and Shallit~\cite[Theorem~3.19]{MSS}.
The exponential growth of Fibonacci numbers gives
\(U_{\Fib}(N)=2D_{\Fib}(N)=\Theta(\log N)\).

\subsection{The Thue--Morse word}
Iterating \(0\mapsto01,\ 1\mapsto10\) on \(0\) gives
\(\TM=0110100110010110\cdots\). Thue~\cite{Thue,Berstel:1995} proved that \(\TM\)
is \emph{overlap-free}, meaning that no factor has exponent greater
than two. The square \(11\) occurs, so \(\CE(\TM)=2\).
Currie and Saari~\cite[Remark~1]{CS} proved that \(u_{\TM}(r)>0\)
whenever \(r\not\equiv1\pmod 6\). Consequently
\[
 U_{\TM}(N)\ge D_{\TM}(N)\ge N-\lceil N/6\rceil=\Omega(N).
\]
Go\v c, Mousavi, and Shallit~\cite[proof of Theorem~2]{GMS} also
showed that \(u_{\TM}(3\cdot2^j)=3\cdot2^j\) for every \(j\ge1\).
Heuberger, Krenn, and Lipnik~\cite[Theorem~P]{HKL} gave a sharper asymptotic
analysis of the cumulative count.

\subsection{The question}
When the critical exponent falls strictly below the Fibonacci value,
must the number of unbordered factors grow at least as fast as some
positive power of \(N\)? We prove the stronger conclusion for the
number of lengths.

\begin{theorem}
For every real \(E<2+\varphi\), \textbf{there exists a real
\(\alpha=\alpha(E)>0\)} such that for every finite alphabet \(\Sigma\),
every infinite word \(X\) over \(\Sigma\) with \(\CE(X)\le E\), and
every integer \(N\ge2\),
\begin{equation}\label{main}
                   U_X(N)\ \ge\ D_X(N)\ \ge\ N^\alpha .
\end{equation}
\label{maint}
\end{theorem}

The order of the quantifiers matters. Once \(E\) is fixed, the same
\(\alpha\) works for all words under the bound and for all alphabet
sizes. For a particular word \(X\) one may take \(E=\CE(X)\).
The Fibonacci example shows why the strict inequality on \(E\) is
necessary. The proof gives an explicit, conservative choice of
\(\alpha\) in~\eqref{parameters}.

\subsection{An intermediate growth rate}
A linear lower bound would be too strong even on two letters. Let
\(\mu\) be the substitution
\[
              \mu(0)=0010011,\qquad \mu(1)=0011001,
\]
and let \(\Ex\) be the infinite word obtained by iterating \(\mu\)
on \(0\). We prove in Appendix~\ref{appendix} that
\begin{equation}\label{example}
 \CE(\Ex)=\frac{32}{9}<2+\varphi,\qquad
 U_{\Ex}(N)=\Theta\bigl(N^{\log_7 5}\bigr).
\end{equation}
Here \(\log_7 5=0.827087\ldots\) is the growth exponent for the
number of words. The two numbers in the logarithm have a direct
explanation. Each substitution multiplies lengths by seven, up to
a bounded adjustment at either end. Five choices of endpoints allow
the construction to continue.

\subsection{Strategy of the proof}
In Section~\ref{trees} we find a word \(W\) of length \(N-1\) that occurs
after two different letters \(a\) and \(b\). We organize selected
unbordered prefixes of \(aW\) and \(bW\) into two trees. If \(D_X(N)\)
is small, both trees have few vertices.

In Section~\ref{paths} we use counts of occurrences in \(W\) to choose
a path in each tree and follow the paths together. Section~\ref{addition}
shows that for many consecutive steps the new length nearly equals
the sum of the two current lengths. Sections~\ref{copies} and~\ref{finish}
turn these approximate equalities into three \emph{exactly} equally
spaced copies of one word. The copies overlap enough to contradict
\(\CE(X)\le E\).

\section{Unbordered prefixes and two trees}\label{trees}

Fix \(E,\Sigma,X,N\) as in Theorem~\ref{maint}, and write \(n=N-1\)
and \(K=D_X(N)\). A word is \emph{ultimately periodic} if a fixed
nonempty block repeats forever from some position on. Such
repetitions give arbitrarily large integer powers. Since \(\CE(X)\)
is finite, \(X\) cannot be ultimately periodic.

For a factor \(v\) of \(X\) and a letter \(c\), we call \(cv\) a
\emph{left extension} of \(v\) if \(cv\) occurs in \(X\). A
\emph{right extension} \(vc\) is defined analogously.

\begin{lemma}[Two left extensions]\label{left}
For every \(n\ge1\) there is a length-\(n\) factor \(W\) of \(X\)
and there are distinct letters \(a,b\in\Sigma\) such that both
\(aW\) and \(bW\) occur in \(X\).
\end{lemma}
\begin{proof}
We recall the argument for this consequence of the
Morse--Hedlund theorem~\cite{MH}. Let \(p_X(j)\) count all
length-\(j\) factors of \(X\). Every factor has a right extension,
so \(p_X(n+1)\ge p_X(n)\). Equality would give each length-\(n\)
factor a unique right extension. The successive length-\(n\)
factors would then follow a deterministic rule on a finite set,
making \(X\) ultimately periodic. Thus \(p_X(n+1)>p_X(n)\).
Grouping the length-\((n+1)\) factors by their length-\(n\)
suffix gives two different left extensions of some suffix \(W\).
\end{proof}

Choose \(W=w_1\cdots w_n\) and \(a,b\) as in Lemma~\ref{left}.
Partition \(\Sigma\) into two disjoint sets \(A,B\) with
\(a\in A\) and \(b\in B\). For example, \(A=\{a\}\) and
\(B=\Sigma\setminus\{a\}\) always work. We call \(A\) and \(B\)
the two \emph{letter classes}. For \(C\in\{A,B\}\), write
\(\bar C=\Sigma\setminus C\), and set \(a_A=a,\ a_B=b\).
The \emph{predecessor} of a copy of a word is the letter immediately
before that copy, when present. We use the partition only to count
copies according to their predecessors. All comparisons of words
use the original letters of \(\Sigma\).

\subsection{The vertex sets and the parent rule}

Let \(P_j=w_1\cdots w_j\) for \(0\le j\le n\), with \(P_0\) the
empty word. We use the index \(r\) for \(P_{r-1}\) because the word
\(a_CP_{r-1}\) has length \(r\).
Call \(zP_j\) a \emph{forbidden suffix for \(C\)} at index \(r\)
if \(z\in C\) and \(0\le j<r-1\). Define
\[
 G_C=\{1\le r\le N: P_{r-1}\text{ has no forbidden suffix for }C
                  \text{ at index }r\}.
\]
For \(r\in G_C\), any border of \(a_CP_{r-1}\) would have the
form \(a_CP_j\) with \(0\le j<r-1\) and would be a suffix of
\(P_{r-1}\). Hence \(a_CP_{r-1}\) is unbordered. In particular,
\begin{equation}\label{size}
           |G_A|\le K,\qquad |G_B|\le K,\qquad K\ge2 .
\end{equation}
The last bound follows because the letters are unbordered and
at least one of \(aw_1,bw_1\) has distinct end letters.

For \(2\le s\le N\), let \(b_s\) be the length of the longest
border of \(P_{s-1}\), taking \(b_s=0\) when no border exists.
Define the parent index \(\lambda(s)=b_s+1\). The corresponding
prefix and suffix of \(P_{s-1}\) are both \(P_{b_s}\).

\begin{lemma}[Parent rule]\label{parent}
If \(r=\lambda(s)\), then for each \(C\in\{A,B\}\),
\[
      s\in G_C\quad\Longleftrightarrow\quad
      r\in G_C\ \text{ and }\ w_{s-r}\in\bar C .
\]
Thus the edges \(\lambda(s)\to s\) for \(s\in G_C\setminus\{1\}\)
define a rooted tree \(\Tree_C\) on \(G_C\) with root \(1\).
\end{lemma}
\begin{proof}
The final \(r\) letters of \(P_{s-1}\) are \(w_{s-r}P_{r-1}\).
A forbidden suffix of length less than \(r\) occurs precisely
when \(P_{r-1}\) already has a forbidden suffix. The length-\(r\)
suffix is forbidden precisely when \(w_{s-r}\in C\). A longer
forbidden suffix \(zP_j\) would make \(P_j\) a border of
\(P_{s-1}\) with \(j>b_s\), which is impossible.
The equivalence follows. Since \(\lambda(s)<s\), repeated passage
to the parent stays in \(G_C\) and ends at \(1\).
\end{proof}

\subsection{Counting occurrences by their end positions}

A \emph{cut} of \(W\) is a position between consecutive letters,
or one of the two ends. Cut \(t\), for \(0\le t\le n\), follows
exactly \(t\) letters. A copy of \(P_{r-1}\) starting at cut \(u\)
ends at cut \(u+r-1\). In particular, \(P_0\) starts and ends
at every cut. For \(1\le r\le N\) define
\[
\begin{aligned}
 \Occ(r)&=\{u:P_{r-1}\text{ occurs in }W\text{ starting at cut }u\},\\
 \Occ_C(r)&=\{u\in\Occ(r):u>0,\ w_u\in\bar C\},\\
 f(r)&=|\Occ(r)|,\qquad F_C(r)=|\Occ_C(r)|.
\end{aligned}
\]
The subscript \(C\) on \(F_C\) records the class to be
\emph{excluded} as a predecessor. For every \(r\), the initial
copy at cut \(0\) has no predecessor and each other copy has exactly
one predecessor. For \(r\le s\), every copy of \(P_{s-1}\) begins
with \(P_{r-1}\). Therefore
\begin{equation}\label{counts}
 f(r)=1+F_A(r)+F_B(r),\qquad
 \Occ_C(s)\subseteq\Occ_C(r),\qquad F_C(s)\le F_C(r).
\end{equation}

For a vertex \(r\) of \(\Tree_C\), let \(\mathcal C_C(r)\) denote
the set of children of \(r\). A vertex with no children is a leaf.

\begin{lemma}[Counting by children]\label{flow}
Every vertex \(r\) of \(\Tree_C\) satisfies
\begin{equation}\label{childsum}
             F_C(r)=\sum_{s\in\mathcal C_C(r)} f(s).
\end{equation}
In particular, \(F_C(r)=0\) at a leaf.
\end{lemma}
\begin{proof}
Fix \(u\in\Occ_C(r)\) and let \(t=u+r-1\) be the end cut.
Among prefixes of \(W\) longer than \(P_{r-1}\) that end at cut \(t\),
choose the shortest, say \(P_{s-1}\). The choice is possible because
\(u>0\) and \(P_t\) ends at cut \(t\).

The word \(P_{r-1}\) is both a prefix and a suffix of \(P_{s-1}\).
A longer proper border \(P_j\) of \(P_{s-1}\) would also end at cut
\(t\), contrary to the minimal choice of \(s\). Hence
\(\lambda(s)=r\), also when \(r=1\). The letter before the final
\(P_{r-1}\) is \(w_u=w_{s-r}\in\bar C\). Lemma~\ref{parent}
now gives \(s\in\mathcal C_C(r)\).

Conversely, let \(s\in\mathcal C_C(r)\) and let \(v\in\Occ(s)\).
The final \(P_{r-1}\) in the copy starting at \(v\) begins at
\(u=v+s-r\), with predecessor \(w_{s-r}\in\bar C\).
No prefix of intermediate length can end at the common end cut,
since such a prefix would be a longer border of \(P_{s-1}\).
The two constructions are inverse, proving~\eqref{childsum}.
\end{proof}

\subsection{Running example}
Take \(N=9\), \(W=\word{01101001}\), \(A=\{0\}\) and \(B=\{1\}\).
The words \(0W\) and \(1W\) begin at positions \(24\) and \(12\)
of \(\TM\), respectively, counting the first letter as position \(1\).
The parent rule gives the following trees.
\[
\begin{array}{c|l|l}
\text{Tree}&\text{Vertices}&\text{Edges}\\ \hline
\Tree_A&1,3,4,6&1\to3,\quad 1\to4,\quad 3\to6\\
\Tree_B&1,2,8&1\to2,\quad 2\to8
\end{array}
\]
For example, the longest border of \(P_5=\word{01101}\) is
\(P_2=\word{01}\), so the parent of \(6\) is \(3\). The starting
cuts of \(P_2\) are \(0,3,6\). Only cut \(3\) has predecessor \(1\).
Accordingly, \(F_A(3)=1=f(6)\), as predicted by~\eqref{childsum}.

\section{Choosing and merging the paths}\label{paths}

We want an edge \(r\to s\) to account for a large share of the
occurrences in~\eqref{childsum}. Always choosing the child with the
largest count could leave too few choices later. The following rule
also takes the number of leaves below each child into account.

\subsection{One path in each tree}

For \(r\in G_C\), let \(\ell_C(r)\) be the number of leaves in
the subtree of \(\Tree_C\) rooted at \(r\). In particular,
\(\ell_C(r)=1\) when \(r\) is a leaf. Define
\[
 x_C(r)=F_C(r)+1,\qquad
 q_C(r,s)=\frac{f(s)+1}{x_C(r)}
       \quad\bigl(s\in\mathcal C_C(r)\bigr).
\]
Adding one keeps \(x_C(r)\) positive all the way to a leaf.
Throughout the proof \(\log\) without a subscript is the natural
logarithm.

\begin{lemma}[Path selection]\label{pathslemma}
For each \(C\in\{A,B\}\) we can choose a path \(\Path_C\) from
the root of \(\Tree_C\) to a leaf, with
\begin{equation}\label{choice}
     1\ge q_C(r,s)\ge \frac{\ell_C(s)}{\ell_C(r)}
                 \quad\text{on every edge }r\to s\text{ of }\Path_C.
\end{equation}
The paths \(\Path_A\) and \(\Path_B\) satisfy
\begin{equation}\label{q}
 \sum_{C\in\{A,B\}}\ \sum_{r\to s\text{ in }\Path_C}
                   -\log q_C(r,s)\le 2\log K .
\end{equation}
\end{lemma}
\begin{proof}
At a nonleaf \(r\), equation~\eqref{childsum} gives \(f(s)\le F_C(r)\)
for every child \(s\), so \(q_C(r,s)\le1\). Summing over children gives
\[
 \sum_{s\in\mathcal C_C(r)} q_C(r,s)
 =\frac{F_C(r)+|\mathcal C_C(r)|}{F_C(r)+1}
 \ \ge\ 1
 =\sum_{s\in\mathcal C_C(r)}\frac{\ell_C(s)}{\ell_C(r)} .
\]
At least one child satisfies~\eqref{choice}. Choose such a child
at each successive vertex, starting from \(1\), until a leaf is
reached. Let \(\Path_C=(r_0,r_1,\ldots,r_k)\) be the resulting path.
Multiplication of~\eqref{choice} along the path yields
\[
 \prod_{j=0}^{k-1}q_C(r_j,r_{j+1})
 \ \ge\
 \prod_{j=0}^{k-1}\frac{\ell_C(r_{j+1})}{\ell_C(r_j)}
 =\frac{\ell_C(r_k)}{\ell_C(r_0)}
 =\frac{1}{\ell_C(1)}\ge\frac1K .
\]
Each intermediate leaf count occurs once above and once below the
fraction bar. The last inequality follows from~\eqref{size}.
Taking negative logarithms for each of \(A\) and \(B\), then adding
the bounds, proves~\eqref{q}.
\end{proof}

\subsection{How to merge the paths}

Keep the paths \(\Path_A,\Path_B\) fixed. A pair \((u,v)\) records
the current vertices, with the vertex of \(\Path_A\) always first.
Begin at \((1,1)\). Compare the next unused vertex of \(\Path_A\)
with the next unused vertex of \(\Path_B\) and advance the path
whose next vertex is smaller. In a tie choose \(\Path_A\).
When one path has reached a leaf, advance the other path until
both paths have reached leaves. Call the resulting ordered list
of steps \(\Merge\).

For a single step, let \(C\) name the class of the path advanced.
Let \(d\) be the old vertex of \(\Path_C\) and \(e\) the unchanged
vertex of \(\Path_{\bar C}\). Write \(d+p\) for the new vertex, so
\(p\) is the increase on \(\Path_C\). The roles of \(d,e\) may
change from one step to the next, even though the order of the
coordinates in \((u,v)\) never changes.

\subsection{Running example continued}
At the root of \(\Tree_A\), the two children \(3,4\) have
\(f(3)=3,\ f(4)=1\) and one leaf each. Thus \(F_A(1)=4\),
\(q_A(1,3)=4/5\), and \(q_A(1,4)=2/5\).
Only \(3\) meets the lower bound \(1/2\) in~\eqref{choice}.
The remaining choices are forced. The paths are
\[
            \Path_A=(1,3,6),\qquad \Path_B=(1,2,8).
\]
The merge \(\Merge\) proceeds as follows. A dash marks an exhausted path.
\[
\begin{array}{c|cc|c|ccc|c}
 \text{Before}&\text{Next }A&\text{Next }B&C&d&e&p&\text{After}\\ \hline
 (1,1)&3&2&B&1&1&1&(1,2)\\
 (1,2)&3&8&A&1&2&2&(3,2)\\
 (3,2)&6&8&A&3&2&3&(6,2)\\
 (6,2)&\text{--}&8&B&2&6&6&(6,8)
\end{array}
\]
For instance, at \((3,2)\) we compare \(6\) with \(8\), so \(\Path_A\)
advances for the second time in succession.

\begin{lemma}[Size of an advance]\label{advances}
At every step of \(\Merge\),
\begin{equation}\label{shifts}
               p\ge e,\qquad 3p\ge d,\qquad p\ge(d+e)/4 .
\end{equation}
The merge contains fewer than \(8\log N\) steps.
\end{lemma}
\begin{proof}
The two vertex lists are increasing. The merge therefore takes
vertices in nondecreasing order, giving \(d+p\ge\max(d,e)\).
By Lemma~\ref{parent}, \(P_{d+p-1}\) ends in
\(w_pP_{d-1}\), with \(w_p\in\bar C\).
If \(p<e\), the prefix \(P_{e-1}\) would end in \(w_pP_{e-1-p}\),
since \(e-1-p\le d-1\). That suffix is forbidden at \(e\) for
\(\bar C\), contradicting \(e\in G_{\bar C}\).

The prefix and suffix of \(P_{d+p-1}\) of length \(d-1\) coincide,
so \(p\) is a period. Since \(\CE(X)<4\), we have \(d+p-1<4p\).
Integrality gives \(3p\ge d\). Adding \(p\ge e\) gives \(4p\ge d+e\).
Each advance multiplies the vertex on the chosen path by at least
\(4/3\). Both paths start at \(1\) and end at most at \(N\).
Thus the total number of advances is at most
\(2\log N/\log(4/3)<8\log N\).
\end{proof}

\section{Why many steps must be close to addition}\label{addition}

Lemma~\ref{advances} gives \(d+p\ge d+e\). We now need many steps
where \(d+p\) is close to \(d+e\). We also need to know how often
an occurrence of a short prefix can be extended to an occurrence
of a longer prefix. A single identity will control both quantities.

\subsection{The two counts at a step}

For one step of \(\Merge\), abbreviate
\[
 x=x_C(d),\qquad y=x_{\bar C}(e),\qquad
 x'=x_C(d+p),\qquad q=q_C(d,d+p).
\]
Define the following functions of the pair of current vertices.
Primes give the values just after the step.
\[
 \begin{array}{lll}
 T=x+y,& M=ex+dy,& L=\max(d,e),\\
 T'=x'+y,& M'=ex'+(d+p)y,& L'=d+p .
 \end{array}
\]
Exchanging the paths exchanges \(d\) with \(e\) and \(x\) with \(y\),
so \(T,M,L\) do not depend on which path advances next. The total
\(T\) decreases from \(N+1\) to \(2\), allowing equality at individual
steps. The purpose of the weights in \(M\) is to make the excess
\(p-e\) appear with a positive coefficient in~\eqref{potential}.

Define the number of failed extensions
\[
             R=|\Occ_{\bar C}(e)\setminus\Occ_{\bar C}(d+p)|.
\]
Thus \(R\) counts starts of \(P_{e-1}\) preceded by a letter of
\(C\) where the longer prefix \(P_{d+p-1}\) does not occur.

\begin{lemma}[Two identities for a step]\label{potentiallemma}
Every step satisfies
\begin{align}
 R &=F_{\bar C}(e)-F_{\bar C}(d+p)=x'+y-qx,\label{error}\\
 M'-qM &=(p-e)y+eR+(1-q)dy .\label{potential}
\end{align}
All three summands in~\eqref{potential} are nonnegative, and
\begin{equation}\label{Tbound}
             T\ge T'\ge\max(qx,y)\ge qT/2 .
\end{equation}
\end{lemma}
\begin{proof}
The nesting in~\eqref{counts} gives the difference of counts in
\eqref{error}. By definition,
\[
 qx=f(d+p)+1=2+F_C(d+p)+F_{\bar C}(d+p).
\]
Subtracting this expression from \(x'+y\) gives \(R\). Replace
\(x'\) by \(qx-y+R\) in \(M'=ex'+(d+p)y\) and subtract \(qM\)
to obtain~\eqref{potential}. Nonnegativity follows from
\(p\ge e\), \(R\ge0\) and \(q\le1\). Finally, \(x'\le x\) and
\(T'=qx+R=x'+y\). The maximum of \(qx,y\) is at least
\((qx+y)/2\ge qT/2\), proving~\eqref{Tbound}.
\end{proof}

For each step define three nonnegative numbers
\[
       \sigma=-\log q,\qquad
       \tau=\log\frac{M'}{qM},\qquad
       \omega=\log\frac{T}{T'}.
\]
The first two measure how closely \(q\) approaches \(1\) and \(M'\)
approaches \(qM\). The third measures the decrease of \(T\).

\begin{lemma}[Sums over the merge]\label{totals}
With all sums over the steps of \(\Merge\),
\begin{equation}\label{sums}
 \sum\sigma\le2\log K,\qquad
 \sum\tau\le3\log K,\qquad
 \sum\omega\ge\tfrac12\log N .
\end{equation}
In addition, \(\omega\le\log2+\sigma\) at each step.
\end{lemma}
\begin{proof}
Each edge of each selected path is taken once, so \eqref{q} gives
the first estimate. At \((1,1)\), equation~\eqref{counts} gives
\(T_{\rm start}=M_{\rm start}=f(1)+1=N+1\). At the final pair
both vertices are leaves, so \(x=y=1\), \(T_{\rm end}=2\),
and \(M_{\rm end}\le2N\).

For every step except the last, the value of \(M'\) equals the
value of \(M\) at the next step. All intermediate logarithms cancel
in the sum of \(\log M'-\log M\). The same cancellation applies to
\(T\). Thus
\[
\begin{aligned}
 \sum\tau
    &=\log(M_{\rm end}/M_{\rm start})+\sum\sigma
      \le\log2+2\log K\le3\log K,\\
 \sum\omega
    &=\log(T_{\rm start}/T_{\rm end})
      =\log((N+1)/2)\ge\tfrac12\log N .
\end{aligned}
\]
Here \(K\ge2\) and \((N+1)/2\ge\sqrt N\).
The last bound follows by taking logarithms of \(T/T'\le2/q\)
from~\eqref{Tbound}.
\end{proof}

\subsection{Selecting consecutive steps}

We now specify the exponent in Theorem~\ref{maint}. Set
\begin{equation}\label{parameters}
\begin{gathered}
 \delta=\min\{1/2,\gamma-E\},\qquad
 h=\left\lceil\log_{5/4}(64/\delta)\right\rceil,\qquad m=h+10,\\
 \rho=100^{-m},\qquad \alpha=\rho/(1000m).
\end{gathered}
\end{equation}
The parameter \(h\) allows enough growth to make the initial lengths
negligible. The extra ten steps in \(m\) leave room to find repeated
advances of the same path. We choose \(\rho\) small enough to control
all the choices of positions in Section~\ref{copies}.

Assume for the rest of the proof, seeking a contradiction, that
\begin{equation}\label{small}
          K<N^\alpha,\quad\text{so}\quad
          \log K<\frac{\rho}{1000m}\log N .
\end{equation}
Call a step \emph{good} if \(\sigma\le\rho\) and \(\tau\le\rho\),
and \emph{bad} otherwise.

\begin{lemma}[A consecutive block of good steps]\label{block}
There are \(m\) consecutive good steps in \(\Merge\) for which the
last step satisfies \(\omega\ge 1/32\).
\end{lemma}
\begin{proof}
Let \(J\) be the number of bad steps. Each bad step contributes
more than \(\rho\) to \(\sum(\sigma+\tau)\), so
\(J\le5\log K/\rho\) by~\eqref{sums}.

To find the last step of the desired block, exclude the first
\(m-1\) steps of \(\Merge\), each bad step and the next \(m-1\)
steps after each bad step. Call the excluded set \(\mathcal E\).
Then \(|\mathcal E|\le m(1+J)\), and every step outside \(\mathcal E\)
ends a block of \(m\) good steps.

If no such block ended with \(\omega\ge1/32\), the steps outside
\(\mathcal E\) would together contribute at most \(8\log N/32\)
by Lemma~\ref{advances}. On \(\mathcal E\) use
\(\omega\le\log2+\sigma\). Thus
\[
 \sum\omega\le
 \frac14\log N+m(1+5\log K/\rho)\log2+2\log K .
\]
Since \(\log2\le\log K\), \(\log2<1\) and \(\rho\le1\), the last
two terms together are at most \(8m\log K/\rho\). Equation~\eqref{small}
would give \(\sum\omega<(\tfrac14+\tfrac8{1000})\log N\), contradicting
the lower bound in~\eqref{sums}.
\end{proof}

\subsection{Estimates within the chosen block}

Fix one block from Lemma~\ref{block} and number the steps
\(0,\ldots,m-1\). Write \((u_i,v_i)\) for the pair just before
step \(i\), and \((u_m,v_m)\) for the pair after the last step.
Thus \(L_i=\max(u_i,v_i)\), \(T_i=x_A(u_i)+x_B(v_i)\), and
\(M_i=v_i x_A(u_i)+u_i x_B(v_i)\) for \(0\le i\le m\).

For \(0\le i<m\), let \(C_i\) be the class of the path advanced
at step \(i\). Use \(d_i,e_i,p_i,x_i,y_i,q_i,R_i\) for the
quantities at step \(i\), and likewise for \(\sigma_i,\tau_i,\omega_i\).
In particular, \(d_i=u_i,e_i=v_i\)
if \(C_i=A\), and \(d_i=v_i,e_i=u_i\) if \(C_i=B\).
We will use the constants
\[
         \beta=3^{-m}/100,\qquad
         \eta=2\rho/\beta=200(3/100)^m .
\]
Since \(m=h+10\) and \((4/5)^h\le\delta/64\), we have
\(\eta\le200(3/100)^{10}\delta/64<10^{-6}\delta\).

\begin{lemma}[Accuracy of the additions]\label{accuracy}
For every \(0\le i<m\),
\begin{align}
 x_i,\ y_i &\ge\beta T_0, \label{mass}\\
 0\le p_i-e_i &\le\eta L_i,\qquad R_i\le8\rho T_0,\label{defect}\\
 e_i&\ge L_i/4,\qquad
 p_i\le(1+4\eta)e_i,\qquad L_{i+1}=d_i+p_i\le3L_i .\label{bounds}
\end{align}
\end{lemma}
\begin{proof}
At every chosen step, \(q_i\ge\exp(-\rho)>0.99\).
At the last step, \(T_m\le\exp(-1/32)T_{m-1}<0.97T_{m-1}\).
The inequalities \(T_m\ge y_{m-1}\) and
\(T_m\ge q_{m-1}x_{m-1}\) show that each of \(x_{m-1},y_{m-1}\)
is at most \(0.99T_{m-1}\). Their sum is \(T_{m-1}\), so each is
at least \(T_{m-1}/100\).

Going backwards along the paths, neither \(x_A(u_i)\) nor
\(x_B(v_i)\) decreases, by~\eqref{counts}. Moreover,
\(T_{i+1}\ge q_iT_i/2\ge T_i/3\) by~\eqref{Tbound}. Hence
\(T_{m-1}\ge3^{-(m-1)}T_0\), which proves~\eqref{mass}.

Now \(\tau_i\le\rho\) gives
\(M_{i+1}-q_iM_i\le(\exp(\rho)-1)q_iM_i\le2\rho M_i\).
Using~\eqref{potential} and \(M_i\le L_iT_i\le L_iT_0\) yields
\begin{equation}\label{joint}
         (p_i-e_i)y_i+e_iR_i\le2\rho L_iT_0 .
\end{equation}
Divide the first term by the lower bound for \(y_i\) in~\eqref{mass}
to get \(p_i-e_i\le\eta L_i\).
If \(d_i=L_i\), then \(e_i\ge p_i-\eta L_i\ge(1/3-\eta)L_i\).
If \(e_i=L_i\), the bound \(e_i\ge L_i/4\) is immediate.
Now the second term of~\eqref{joint} gives \(R_i\le8\rho T_0\),
and \(p_i\le e_i+\eta L_i\le(1+4\eta)e_i\).
Finally the new maximum is \(d_i+p_i\le(2+\eta)L_i<3L_i\).
\end{proof}

\section{From counts to copies in the word}\label{copies}

Each step of the merge supplies two ways to locate a shorter
prefix inside a longer prefix. We can stay at the beginning or
move to the start of a suffix. Our aim is to find a single starting
cut from which \emph{every} sequence of these choices works.

\subsection{Moving the starting cut}

For \(0\le i\le m\), let \(S_i=\Occ(L_i)\) be the set of starting
cuts of \(P_{L_i-1}\) in \(W\). For a set \(S\) of integers and an
integer \(p\), write \(S+p=\{s+p:s\in S\}\).

\begin{lemma}[The two choices]\label{shiftslemma}
For \(1\le i<m\),
\begin{equation}\label{shiftsets}
     S_{i+1}\subseteq S_i,\qquad
     |(S_{i+1}+p_i)\setminus S_i|\le8\rho T_0 .
\end{equation}
\end{lemma}
\begin{proof}
Staying at the same cut works because \(L_{i+1}\ge L_i\).
For the second choice, fix \(s\in S_{i+1}\). By the parent rule,
\(P_{L_{i+1}-1}=P_{d_i+p_i-1}\) ends in \(w_{p_i}P_{d_i-1}\)
with \(w_{p_i}\in\bar C_i\). Hence \(s+p_i\in\Occ_{C_i}(d_i)\).

If \(d_i\ge e_i\), then \(d_i=L_i\) and the shifted cut already
belongs to \(S_i\). Suppose \(d_i<e_i\). The preceding step must
have advanced the other path to \(e_i\), since the newly reached
vertex is always the larger one. Consequently
\[
 C_{i-1}=\bar C_i,\qquad e_{i-1}=d_i,\qquad
 d_{i-1}+p_{i-1}=e_i .
\]
By the definition of \(R\),
\[
       R_{i-1}=|\Occ_{C_i}(d_i)\setminus\Occ_{C_i}(e_i)|.
\]
Every failure of the shifted cut to belong to \(S_i=\Occ(e_i)\)
contributes to this difference. The bound for \(R_{i-1}\)
in~\eqref{defect} proves~\eqref{shiftsets}.
\end{proof}

\subsection{One cut that works for all choices}

For a proposed starting cut \(t\in S_m\), let \(B_m(t)=\{t\}\)
and define, in descending order from \(i=m-1\) to \(1\),
\[
          B_i(t)=B_{i+1}(t)\cup\bigl(B_{i+1}(t)+p_i\bigr).
\]
For example, \(B_{m-2}(t)\) consists of \(t\), \(t+p_{m-1}\),
\(t+p_{m-2}\), and \(t+p_{m-1}+p_{m-2}\), with any duplicates
counted just once. In general
\begin{equation}\label{subsets}
 B_i(t)=\left\{t+\sum_{k\in J}p_k:
                 J\subseteq\{i,\ldots,m-1\}\right\},
\end{equation}
where the empty sum is zero.

\begin{lemma}[Simultaneous choices]\label{choices}
There exists \(t\in S_m\) such that
\begin{equation}\label{simultaneous}
                    B_i(t)\subseteq S_i\qquad(1\le i\le m).
\end{equation}
\end{lemma}
\begin{proof}
Consider a first failure while working backwards from \(S_m\).
By~\eqref{shiftsets} only a shifted move can fail. Fix the index
\(i\) of that move and a subset \(J\subseteq\{i+1,\ldots,m-1\}\)
of previously chosen shifts. Just before the failure the cut is
\(s=t+\sum_{k\in J}p_k\in S_{i+1}\), and \(s+p_i\notin S_i\).
For fixed \(i,J\), distinct values of \(t\) give distinct shifted
cuts. Thus at most \(8\rho T_0\) values of \(t\) fail for this choice.

The number of pairs \((i,J)\) is
\(\sum_{i=1}^{m-1}2^{m-1-i}=2^{m-1}-1<2^m\).
The union of the sets of failing cuts has size at most
\(2^m\,8\rho T_0\). On the other hand,
\[
 |S_m|= f(L_m)=q_{m-1}x_{m-1}-1
 \ge \tfrac12 q_{m-1}x_{m-1}
 \ge \beta T_0/3 .
\]
The first inequality uses \(f(L_m)\ge1\). The second uses
\(q_{m-1}>0.99\) and~\eqref{mass}. Finally
\((\beta/3)/(2^m\,8\rho)=(100/6)^m/2400>1\), since \(m\ge10\).
So at least one cut \(t\) satisfies~\eqref{simultaneous}.
\end{proof}

\subsection{Extending the copies}

Fix a cut \(t\) supplied by Lemma~\ref{choices}. At every cut in \(B_i(t)\)
we already have a copy of \(P_{L_i-1}\). We now show how far these
copies can be extended while keeping all the copies identical. Define words \(V_i\) and a constant \(c_0\) by
\[
 V_1=P_{L_1-1},\qquad V_{i+1}=P_{p_i}V_i\quad(1\le i<m),
 \qquad c_0=\min(d_1,e_1)+1 .
\]

\begin{lemma}[Common words at the selected cuts]\label{extend}
For \(1\le i\le m\), a copy of \(V_i\) begins at every cut in
\(B_i(t)\). Moreover,
\begin{equation}\label{length}
               |V_i|=u_i+v_i-c_0\ge L_i-1 .
\end{equation}
\end{lemma}
\begin{proof}
Every cut in \(B_1(t)\) starts \(V_1\) by~\eqref{simultaneous}.
Suppose every cut in \(B_i(t)\) starts \(V_i\), and fix \(s\in B_{i+1}(t)\).
Since \(s\in S_{i+1}\) and \(L_{i+1}-1=d_i+p_i-1\ge p_i\),
the first \(p_i\) letters after cut \(s\) form \(P_{p_i}\).
The recursive definition of \(B_i(t)\) gives \(s+p_i\in B_i(t)\),
so the next \(|V_i|\) letters form \(V_i\). The concatenation
starting at \(s\) is \(P_{p_i}V_i=V_{i+1}\).

At \(i=1\) we have \(u_1+v_1-c_0=L_1-1=|V_1|\).
Each step adds \(p_i\) to both \(|V_i|\) and \(u_i+v_i\).
Also \(\min(u_i,v_i)\ge\min(u_1,v_1)=c_0-1\).
These facts give~\eqref{length}.
\end{proof}

\subsection{Why the golden ratio appears}\label{intuition}

Suppose three copies of a word \(V\) start at cuts \(s,s+p,s+2p\)
and \(|V|\ge p\). Comparing the first copy with the second, and
the second with the third, shows that the entire factor of length
\(2p+|V|\) has period \(p\). The exponent is at least
\[
                         2+\frac{|V|}{p}.
\]
The two gaps between the copies account for the \(2\).

To see where \(\varphi\) comes from, temporarily ignore the small
error \(p_i-e_i\) and the initial constant \(c_0\). Then
\(|V_i|/p_i\) is approximately \((d_i+e_i)/e_i=1+d_i/e_i\).
In the ideal case \(p_i=e_i\), write \(r=d_i/e_i\).
Advancing the same path again changes the ratio to \(1+r\).
Switching paths changes the ratio to \(1/(1+r)\).
The positive solution of \(r=1/(1+r)\) is \(1/\varphi\).
If the current ratio is smaller than \(1/\varphi\), either choice
makes the next ratio larger than \(1/\varphi\).
Thus one of two consecutive steps should give a length-to-spacing
ratio close to or above \(1+1/\varphi=\varphi\).

The remaining issue is the spacing. Two shifts that ought to
coincide under exact addition may initially be only approximately
equal. If the shifts differ, the resulting copies of \(V_i\) start
so close together that they force a fourth power. The next section
makes both estimates precise.

\section{Three equally spaced copies}\label{finish}

For \(0\le i<m\) put \(r_i=d_i/e_i\).

\begin{lemma}[Choosing the spacing]\label{ratiolemma}
One can choose \(i\in\{h+1,h+2\}\) with
\begin{equation}\label{ratio}
                       r_i\ge 1/\varphi-4\eta .
\end{equation}
For this \(i\), the same path advances again at some step \(j\)
with \(i<j\le i+5\).
\end{lemma}
\begin{proof}
Set \(k=h+1\). If \(r_k\) satisfies~\eqref{ratio}, choose \(i=k\).
Otherwise, if \(C_{k+1}=C_k\), then
\(r_{k+1}=r_k+p_k/e_k\ge r_k+1\).
If \(C_{k+1}\ne C_k\), then by~\eqref{bounds},
\[
       r_{k+1}=\frac{1}{r_k+p_k/e_k}
          \ge \frac{1}{1/\varphi-4\eta+1+4\eta}
          =\frac1\varphi .
\]
In both cases \(i=k+1\) works.

For every chosen step \(k\), inequalities~\eqref{shifts} and
\eqref{bounds} give \(r_k\le3p_k/e_k\le3(1+4\eta)<4\).
Consecutive advances of one path increase the ratio by at least
one each time. Five consecutive advances would therefore give a
ratio greater than four. Among the five steps following \(i\),
at least one must advance \(\Path_{C_i}\).
All five steps exist because \(i+5\le h+7<m\).
\end{proof}

\begin{lemma}[Exact spacing]\label{triple}
Choose \(i\) as in Lemma~\ref{ratiolemma}. Let \(j>i\) be the
first subsequent step with \(C_j=C_i\), and define
\(b_*=\sum_{i<k<j}p_k\). Then \(p_j=b_*+p_i\), and three copies
of \(V_i\) begin at cuts
\begin{equation}\label{three}
                    t+b_*,\qquad t+p_j,\qquad t+p_j+p_i .
\end{equation}
\end{lemma}
\begin{proof}
All advances strictly between \(i\) and \(j\) are on the path
that was unchanged at \(i\). Therefore \(e_j=e_i+b_*\).
The bounds in~\eqref{defect} and~\eqref{bounds} imply
\[
 \bigl|p_j-(b_*+p_i)\bigr|
   =\bigl|(p_j-e_j)-(p_i-e_i)\bigr|
   \le\eta(L_j+L_i)\le (3^5+1)\eta L_i<L_i/6 .
\]
The cuts \(t+p_j\) and \(t+b_*+p_i\) belong to \(B_i(t)\) by
\eqref{subsets}, using the subsets \(\{j\}\) and \(\{i,\ldots,j-1\}\).
Both cuts start \(V_i\) by Lemma~\ref{extend}.
Since \(L_i\ge2\), equation~\eqref{length} gives
\(|V_i|\ge L_i-1\ge L_i/2\).
If the two cuts had positive distance \(s<L_i/6\), their overlapping
copies would form a factor of period \(s\) and exponent at least
\(1+|V_i|/s>4\), contradicting \(\CE(X)<4\).
The cuts must coincide, proving \(p_j=b_*+p_i\).

Finally, the subsets \(\{i+1,\ldots,j-1\}\), \(\{j\}\), and
\(\{i,j\}\) in~\eqref{subsets} give the three cuts in~\eqref{three}.
The first subset is empty if \(j=i+1\). The two successive gaps
are now both exactly \(p_i\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{maint}]
Assume~\eqref{small} and use the index \(i\) of Lemma~\ref{ratiolemma}.
By~\eqref{shifts}, every advance increases the sum of the two
vertices by at least one quarter of that sum. At least \(h\)
advances separate the pairs at indices \(1\) and \(i\). Hence
\[
 d_i+e_i\ge(5/4)^h(d_1+e_1),\qquad
 e_i\ge L_i/4\ge(d_i+e_i)/8 .
\]
Since \(c_0\le d_1+e_1\), we obtain \(c_0/e_i\le8(4/5)^h\le\delta/8\).
Using~\eqref{length}, \eqref{ratio} and~\eqref{bounds} gives
\[
 \frac{|V_i|}{p_i}
 =\frac{1+r_i-c_0/e_i}{p_i/e_i}
 \ge\frac{\varphi-4\eta-\delta/8}{1+4\eta}
 >\varphi-\delta>1 .
\]
The strict estimate uses \(\eta<10^{-6}\delta\) and \(\varphi<2\).
The three copies in Lemma~\ref{triple} therefore overlap and form a
factor of period \(p_i\) and length \(2p_i+|V_i|\). The exponent
exceeds \(2+\varphi-\delta\ge E\), a contradiction. Thus
\(D_X(N)\ge N^\alpha\). Since \(U_X(N)\ge D_X(N)\), the proof
of Theorem~\ref{maint} is complete.
\end{proof}

\section*{Declaration of AI Usage}

Much of this paper was written by GPT 6.3 Astra.  The problem itself
arose from discussions of the author with Narad Rampersad.
The material in the Appendix was written by the author without AI
assistance.  The proof of Theorem~\ref{maint} has been formalized in
LEAN and verified.  All files can be found at
\url{https://cs.uwaterloo.ca/~shallit/papers.html} .

\appendix
\section{An example}
\label{appendix}

Recall that
\(\mu(0)=0010011,\ \mu(1)=0011001\) and that \(\Ex\) is the fixed
point of \(\mu\) beginning with \(0\). 
In this appendix we prove
\begin{proposition}
The critical exponent of \(\Ex\) is $32/9$ and there are
$\Theta(N^{\log_7 5})$ unbordered factors of length $\leq N$.
\end{proposition}

\begin{proof}
We use {\tt Walnut}, a prover for automatic sequences \cite{S23}, and
the symbolic algebra system {\tt Maple}.  It suffices to prove
the following claims.
\begin{itemize}
\item[(a)] There is a linear representation $(v,\gamma, w)$
of rank $32$ for the number
of unbordered factors of length $\leq N$.
\item[(b)] The minimal polynomial of $\gamma(0)$ is 
$X^3(X-5)(X-3)(X-1)$.
\item[(c)] The number of unbordered factors of length $\leq 3 \cdot 7^n$
is ${{79}\over {10}} 5^n + 3/2$ for $n \geq 1$.
\item[(d)] For all nonempty factors $f$, the
inequality $9|f| < 32\per(f)$ holds.
\item[(e)] There are infinitely many factors $f$ such that
$9|f| = 32\per(f) - 6$ holds.
\end{itemize}

It suffices
to write the following first-order statements that prove the claims and run
{\tt Walnut} on them.
\begin{verbatim}
morphism mu "0->0010011 1->0011001":
promote Z mu:
# generates 2-state automaton Z for fixed point of morphism

def zfactoreq "?msd_7 At,u (t>=i & t<i+n & t+j=u+i) => Z[t]=Z[u]":
# Does Z[i..i+n-1]=Z[j..j+n-1]?
# 44 states

def zbord "?msd_7 j>=1 & j<n & $zfactoreq(i,(i+n)-j,j)":
# Z[i..i+n-1] has a border of length j
# 58 states

def zunbord "?msd_7 Aj ~$zbord(i,j,n)":
# Is $Z[i..i+n-1]$ unbordered?
# 26 states

def znovel "?msd_7 Aj (j<i) => ~$zfactoreq(i,j,n)":
# the factor Z[i..i+n-1] is "novel"; it never appeared before position i
# 13 states

def zun "?msd_7 $zunbord(i,n) & $znovel(i,n)":
# the factor Z[i..i+n-1] is novel and unbordered
# 18 states

def zuncount  n "?msd_7 $zun(i,m) & m<=n":
# generates linear representation counting number of unbordered
# factors of length <=n
# 32 states

def zperi "?msd_7 p>0 & p<=n & Aj (j>=i & j+p<i+n) => Z[j]=Z[j+p]":
# the factor Z[i..i+n-1] has period p
# 61 states

eval a329a "?msd_7 Ai,n,p $zperi(i,n,p) => 9*n<32*p":
# check that all factors f satisfy 9|f|<32per(f)

eval a329b "?msd_7 Ax Ei,n,p n>x & $zperi(i,n,p) & 9*n+6=32*p":
# check that infinitely many factors satisfy 9|f|=32per(f)-6
\end{verbatim} 

\begin{itemize}
\item[(a)] The {\tt Walnut} command {\tt zuncount} above generates
a linear representation in {\tt Maple} format. It consists
of $(v, \gamma, w)$, where $v$ is a row vector, $w$ is a column vector,
and $\gamma:\{0,1,2,3,4,5,6\}^* \rightarrow \Z$ is a morphism.
If $x$ is the base-$7$ representation of $n$,
starting with the most significant digit, then
there are $v \gamma(x) w$ unbordered factors $\leq n$.

\item[(b)]   This can be computed in {\tt Maple} using the {\tt minpoly}
command on the matrix $\gamma(0)$.

\item[(c)]  The representation of $N = 3 \cdot 7^n$ is 
$3 \overbrace{00\cdots 0}^n$, so the number of unbordered factors
of length $\leq N$ is $v \gamma(3) \gamma(0)^n w$.  Since a matrix
satisfies its linear polynomial, by the fundamental theorem of linear
recurrences we know that each
entry of the matrix $\gamma(0)^n$ are of the form
$a \cdot 5^n + b \cdot 3^n + c$, for some constants $a,b,c$, and so
the same is true of $v \gamma(3) \gamma(0)^n w$.  Solving using the
values for $n = 3,4,5$ we get $a = 79/10$, $b = 0$, $c = 3/2$.

Since the number of unbordered factors of length $\leq N$ is an increasing
function of $N$, the values at $3 \cdot 7^n$ are enough to show
that this number is $\Omega(N^{\log_7 5})$.

\item[(d)] The command {\tt a329a} proves that every factor $f$
satisfies $9|f| < 32\per(f)$, and hence has exponent
$< 32/9$.

\item[(e)]   The command {\tt a329b} proves that there are arbitrarily
large factors $f$ with $9|f| = 32\per(f) - 6$.  Combining this with the
bound from (d), we get that there are arbitrarily large factors with
$|f|/\per(f) > 32/9 - {{64} \over {27|f|}}$.  This tends to $32/9$ from below,
as $|f|$ tends to infinity.
\end{itemize}

\end{proof}

\end{document}